\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{txfonts}
\usepackage{microtype}
\usepackage{xcolor,graphicx,booktabs,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds}
\usepackage{caption,needspace,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,allcolors=blue!65!black]{hyperref}
\hypersetup{pdftitle={Squashed entanglement, PPT distillation, and the antisymmetric state},pdfauthor={Mark M. Wilde}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Dbin}{D_{\mathrm{bin}}}
\newcommand{\Esq}{E_{\mathrm{sq}}}
\newcommand{\Nt}{N_\tau}
\newcommand{\Et}{E_N^\tau}
\newcommand{\ED}{E_{D,\mathrm{PPT}}}
\newcommand{\EPD}{E_{PD,\mathrm{PPT}}}
\newcommand{\cN}{\mathcal N}
\newcommand{\cM}{\mathcal M}
\newcommand{\cF}{\mathcal F}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\norm}[1]{\left\|#1\right\|}
\definecolor{retain}{HTML}{24658A}
\definecolor{loss}{HTML}{9A5A19}
\definecolor{pale}{HTML}{EAF2F7}
\allowdisplaybreaks[2]
\AtBeginDocument{%
  \lefthyphenmin=2\relax
  \righthyphenmin=3\relax
  \setlength{\abovedisplayskip}{6pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{6pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{4pt plus 2pt minus 2pt}%
}

\begin{document}
\thispagestyle{plain}
\vspace*{0.15in}
\begin{center}
{\LARGE\bfseries Squashed entanglement, PPT distillation,\\
and the antisymmetric state\par}
\vspace{1.1em}
{\large Mark M. Wilde\par}
\vspace{0.5em}
{\itshape School of Electrical and Computer Engineering, Cornell University\\
Ithaca, New York, USA\par}
\vspace{0.9em}
{\large November 30, 2026\par}
\end{center}
\vspace{0.4em}

\begin{abstract}
Squashed entanglement quantifies the correlations in a shared quantum state that cannot be removed by conditioning on compatible quantum side information. Although it can increase under completely positive-partial-transpose-preserving (PPT) operations, we prove that it bounds the entanglement these operations can distill. If a PPT channel produces an output with fidelity at least $1-\varepsilon$ to a maximally entangled state of local dimension $M$, then the input has squashed entanglement at least $\log_2M-h_2(\varepsilon)-\varepsilon\log_2(M+1)$, where $h_2$ is the binary entropy and $0\leq\varepsilon<1$. The bound controls deterministic and heralded expected yields and implies both vanishing-error asymptotic converses. Its proof relates conditional mutual information to partial-transpose norms by a completely positive comparison and relative-entropy data processing. This relation resolves the conjecture of Christandl, Schuch, and Winter: the antisymmetric state has squashed entanglement $\log_2((d+2)/d)$ in every even local dimension $d$. Thus their proposed extension is optimal among all quantum extensions. Allowing Hermitian filter amplitudes also proves that tempered logarithmic negativity lower bounds squashed entanglement. Together with explicit classical extensions, this semidefinite bound gives one ebit for every mixture of $(\ket{ii}-\ket{jj})/\sqrt2$, $i<j$, in local dimensions three and four, including Lami and Regula's qutrit irreversibility state. 
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:introduction}
\subsection{Background and motivation}
How much nearly perfect entanglement can be extracted from a given noisy bipartite state? Entanglement distillation usually permits local operations and classical communication (LOCC). A useful enlargement allows all channels that remain completely positive when the input and output on one party are transposed. These completely positive-partial-transpose-preserving channels, called PPT channels here, admit a semidefinite description of distillation tests~\cite{Rains2001}. An upper bound valid for PPT channels consequently also bounds LOCC distillation.

Squashed entanglement measures the correlations between two systems that remain after conditioning on an arbitrary quantum extension~\cite{ChristandlWinter2004}. It is additive and upper bounds LOCC distillable entanglement. Recent work establishes that it also cannot increase on average under separable instruments~\cite[Corollary~4.1]{WildeSeparable2026}, for which each outcome admits a Kraus representation by products of local operators. This monotonicity gives bounds on entanglement and private-state distillation under separable operations~\cite[Corollary~5.1]{WildeSeparable2026}; a private state has a key part and auxiliary shield systems, and a maximally entangled state is the case with trivial shields. The present entanglement-distillation converse applies to the larger class of PPT channels.

This enlargement requires a different argument. Christandl showed that squashed entanglement is not monotone under PPT operations~\cite[Corollary~4.21]{Christandl2006}. A PPT channel can prepare a fixed PPT-entangled state, meaning an entangled state with positive semidefinite partial transpose, from a product input. Squashed entanglement is positive on every entangled state~\cite{BrandaoChristandlYard2011}. Thus the separable-monotonicity theorem alone cannot give a PPT converse. We instead control the maximally entangled target through a conditional-mutual-information inequality.

We prove such a converse directly at finite error. The starting point is an effect $Q$ that accepts the input state with high probability. The operator norm of its partial transpose bounds a completely positive comparison needed in relative-entropy data processing. This gives a lower bound on conditional mutual information for every finite-dimensional extension, with no bound on the finite dimension of its conditioning system. Applying the estimate to typical outcomes of repeated binary tests removes an intermediate continuity term and yields the one-shot converse.

The \emph{antisymmetric state}, the normalized projector onto the antisymmetric subspace of $\mathbb C^d\otimes\mathbb C^d$, exhibits a separation between preparation and extraction. Under LOCC, its entanglement cost, the asymptotic rate of maximally entangled qubit pairs needed for preparation, stays bounded away from zero as $d$ grows, while its distillable secret key tends to zero~\cite{ChristandlSchuchWinter2010,ChristandlSchuchWinter2012}. Christandl, Schuch, and Winter used an explicit extension to upper bound its squashed entanglement and establish this separation; they conjectured equality in even dimensions. We prove the matching lower bound for every quantum extension of arbitrary finite dimension. Together with Rains's PPT distillation rate~\cite[Corollary~5.6]{Rains2001}, this determines the squashed entanglement exactly in even dimensions and proves the proposed extension optimal.

The same argument gives a computable lower bound on squashed entanglement. A filter amplitude may have negative eigenvalues even though its success effect must be positive semidefinite. Allowing Hermitian contractions connects our exact filtering bound to the tempered logarithmic negativity of Lami and Regula~\cite[Eqs.~(11)--(13)]{LamiRegula2023}. Their quantity was developed as an entanglement-cost lower bound; we prove that it also lower bounds squashed entanglement. It depends on the state's support and vanishes on full-rank states, but is exact for the pair-state mixtures studied below, including their qutrit irreversibility example. Thus the method also gives exact values when squashed entanglement exceeds PPT distillable entanglement.

The test constructions have important precedents. Rains used typical sums of projectors for PPT-distillation lower bounds~\cite[Theorems~6.1 and~6.4]{Rains2001}. Lami extended the measurement expression to arbitrary positive operator-valued measures~\cite[Eq.~(9)]{Lami2026} and identified its regularization with PPT distillable entanglement~\cite[Theorem~1, Eq.~(10)]{Lami2026}. We establish the additional comparison with half of ordinary conditional mutual information for the binary specialization, valid for each quantum extension. Section~\ref{sec:binary} explains how this step differs from Lami's conditional quadratic-form bounds.

\subsection{Summary of results}
Our main operational statement is Theorem~\ref{thm:one-shot}. If a PPT channel converts a finite-dimensional state $\rho_{AB}$ into a state with fidelity at least $1-\varepsilon$ to a maximally entangled state of Schmidt rank $M$, then
\begin{equation}\label{eq:intro-main}
\log_2M-h_2(\varepsilon)-\varepsilon\log_2(M+1)\leq\Esq(A;B)_\rho.
\end{equation}
The binary entropy $h_2$ and the fidelity convention are defined in Section~\ref{sec:preliminaries}. In particular, for $0\leq\varepsilon<1$, the one-shot PPT distillable entanglement obeys
\begin{equation}\label{eq:intro-one-shot}
\ED^{(1),\varepsilon}(\rho)
\leq\frac{\Esq(\rho)+h_2(\varepsilon)+\varepsilon\log_2(3/2)}{1-\varepsilon}.
\end{equation}
The same finite-error theorem applies to an arbitrary correlated input; an independent-copy assumption enters only when deriving an asymptotic rate.

Corollary~\ref{cor:probabilistic} gives a non-asymptotic bound for a heralded protocol, in which a success flag is available and the yield is weighted by its probability. Following the passage from finite-error to asymptotic expected yields in~\cite[Section~IV]{EisertWilde2022} and~\cite[Section~VI]{MurrayEtAl2026}, Theorem~\ref{thm:asymptotic} gives
\begin{equation}\label{eq:intro-asymptotic}
\ED(\rho)\leq\EPD(\rho)\leq\Esq(\rho).
\end{equation}
Here $\EPD$ permits heralded success and $\ED$ requires a deterministic output. Both use vanishing error. No PPT monotonicity of squashed entanglement is assumed.

The information inequality behind these results is Theorem~\ref{thm:binary}. For an effect $0\leq Q\leq I$, set $p=\Tr[Q\rho]$, $t=\norm{T_B(Q)}$, and $r=\norm{T_B(I-Q)}$, where $T_B$ denotes partial transposition on $B$. With $\Dbin$ denoting binary relative entropy, every extension $\omega_{ABE}$ of $\rho_{AB}$ satisfies
\begin{equation}\label{eq:intro-binary}
\Dbin\!\left(p\middle\|\frac{t}{t+r}\right)-\log_2(t+r)
\leq\frac12 I(A;B|E)_\omega.
\end{equation}
The definition of $\Dbin$ and its expansion appear in~\eqref{eq:binary-relative-entropy}--\eqref{eq:binary-normalization}. The left side is the binary specialization of Lami's measurement expression~\cite[Eq.~(9)]{Lami2026}. Theorem~\ref{thm:binary} bounds it for each quantum extension, without requiring an optimizing extension or a bound on the dimension of the conditioning system.

The exact filtering bound also gives Corollary~\ref{cor:tempered}: for the tempered logarithmic negativity $\Et$, defined in~\eqref{eq:tempered-log},
\begin{equation}\label{eq:intro-tempered}
\Et(\rho)\leq\Esq(\rho).
\end{equation}
Its semidefinite program therefore provides lower bounds on the infimum over all quantum extensions in the definition of squashed entanglement.

For exact evaluations, let $F_d$ be the swap operator, $P_-=(I-F_d)/2$, and $\alpha_d=P_-/\binom d2$ be the antisymmetric state. Theorem~\ref{thm:antisymmetric} states that
\begin{equation}\label{eq:intro-antisymmetric}
\Esq(\alpha_d)=\ED(\alpha_d)=\log_2\frac{d+2}{d},
\qquad d\geq2\text{ even}.
\end{equation}
The new equality is the evaluation of squashed entanglement; the PPT-distillation value was already established by Rains. For odd $d$, we obtain a lower bound and retain the Christandl--Schuch--Winter upper bound, without claiming equality.

Proposition~\ref{prop:pair-mixtures} gives another exact family: for $d=3,4$ and every probability distribution $(p_{ij})_{i<j}$,
\begin{equation}\label{eq:intro-pair-mixtures}
\Esq\!\left(\sum_{i<j}p_{ij}\proj{\varphi_{ij}}\right)=1,
\qquad
\ket{\varphi_{ij}}=\frac{\ket{ii}-\ket{jj}}{\sqrt2}.
\end{equation}
The uniform qutrit mixture is the state $\omega_3$ of Lami and Regula~\cite[Eq.~(19)]{LamiRegula2023}. Its previously known PPT distillation rate is $\log_2(3/2)$, so~\eqref{eq:intro-pair-mixtures} gives an explicit strict instance of our converse. Finally, Corollary~\ref{cor:werner-holevo} transfers~\eqref{eq:intro-antisymmetric} to the squashed entanglement of the Werner--Holevo channel through its established teleportation simulation.

\subsection{Paper organization}
Section~\ref{sec:preliminaries} fixes the conventions and operational models. Section~\ref{sec:filtering} develops the exact filtering bound of Theorem~\ref{thm:accepting}, its tempered-negativity consequence in Corollary~\ref{cor:tempered}, and the robust estimate of Lemma~\ref{lem:robust}. Section~\ref{sec:binary} uses that estimate to establish the binary-relative-entropy inequality~\eqref{eq:binary-cmi} in Theorem~\ref{thm:binary}. Section~\ref{sec:distillation} derives the one-shot converse of Theorem~\ref{thm:one-shot}, the heralded version of Corollary~\ref{cor:probabilistic}, and the asymptotic rates of Theorem~\ref{thm:asymptotic}. Section~\ref{sec:evaluations} gives the antisymmetric-state evaluation, the mixed-state family~\eqref{eq:intro-pair-mixtures}, and the channel consequence. Section~\ref{sec:conclusion} discusses remaining questions.

\section{Preliminaries}\label{sec:preliminaries}
We first collect the entropy identities used in the proof and specify exactly which distillation procedures are allowed. We take all Hilbert spaces to be finite dimensional. The dimension of an extension system is unrestricted among finite values. Logarithms are taken to base two. We write $d_A$ for the dimension of $A$, $I_A$ for its identity, $\norm{X}$ for the operator norm, and $\norm{X}_1\coloneqq\Tr\sqrt{X^\dagger X}$ for the trace norm. An effect satisfies $0\leq Q\leq I$; a projector is a self-adjoint idempotent. Tensor factors are arranged in their named system order, and identities on unchanged systems are sometimes suppressed. We use the standard background developed in~\cite{Wilde2017}.

\subsection{Entropy, distance, and extensions}
The proof compares conditional entropies before and after a filtering channel. We collect the entropy identities, distance estimates, and binary relative entropy needed for that comparison.

For a state $\omega_{ABE}$, the von Neumann entropy, conditional entropy, and conditional mutual information are defined as
\begin{align}
H(A)_\omega&\coloneqq-\Tr[\omega_A\log_2\omega_A],\label{eq:entropy}\\
H(A|E)_\omega&\coloneqq H(AE)_\omega-H(E)_\omega,\label{eq:conditional-entropy}\\
I(A;B|E)_\omega&\coloneqq H(B|E)_\omega-H(B|AE)_\omega.\label{eq:cmi}
\end{align}
We set $0\log_2 0=0$. Conditional mutual information is nonnegative by strong subadditivity~\cite{LiebRuskai1973}. Squashed entanglement is defined as~\cite{ChristandlWinter2004}
\begin{equation}\label{eq:squashed}
\Esq(A;B)_\rho\coloneqq
\frac12\inf\left\{I(A;B|E)_\omega:\Tr_E[\omega_{ABE}]=\rho_{AB}\right\}.
\end{equation}
The infimum includes all finite-dimensional extensions. We use the tensor-product additivity established in~\cite[Proposition~4]{ChristandlWinter2004}:
\begin{equation}\label{eq:additivity}
\Esq(A^n;B^n)_{\rho^{\otimes n}}=n\Esq(A;B)_\rho.
\end{equation}
The proof of our information inequality only uses the corresponding additivity of conditional mutual information on a fixed product extension, which follows by expanding the four entropies in~\eqref{eq:cmi}.

For states $\rho$ and $\sigma$, fidelity is defined as
\begin{equation}\label{eq:distances}
F(\rho,\sigma)\coloneqq\norm{\sqrt\rho\sqrt\sigma}_1^2.
\end{equation}
Fidelity is the transition probability appearing in Uhlmann's theorem~\cite{Uhlmann1976}. The normalized trace distance is $\frac12\norm{\rho-\sigma}_1$. We use the name sine distance for $\sqrt{1-F(\rho,\sigma)}$~\cite{Rastegin2006}. For a pure target, $F(\rho,\proj\psi)=\bra\psi\rho\ket\psi$. Thus our error criterion is infidelity. Trace-distance error at most $\varepsilon$ implies this criterion with the same $\varepsilon$, by applying the target projector as a test. Sine-distance error at most $\varepsilon$ implies infidelity at most $\varepsilon^2$.

For a state $\omega$ and a positive semidefinite comparison operator $X$, Umegaki relative entropy is defined as~\cite{Umegaki1962}
\begin{equation}\label{eq:relative-entropy}
D(\omega\|X)\coloneqq\Tr[\omega(\log_2\omega-\log_2X)],
\end{equation}
with value $+\infty$ unless $\supp\omega\subseteq\supp X$. The comparison operator need not have trace one. Data processing under a channel remains valid~\cite{Lindblad1975}; see also~\cite[Theorem~11.8.1]{Wilde2017}. For $X\ne0$, write $X=c\sigma$ with $c=\Tr X>0$ and $\sigma$ a state, apply the usual inequality to $D(\omega\|\sigma)$, and subtract $\log_2c$. For $X=0$, both relative entropies are infinite. With an unnormalized comparison, relative entropy can be negative. We will use nonnegativity only when both arguments are states. For direct sums, each nonzero block contributes its relative entropy with its actual trace. In particular,
\begin{equation}\label{eq:block-relative}
D(q\tau\oplus s\|Y\oplus r)
=qD(\tau\|Y)+q\log_2q+s\log_2s-s\log_2r,
\end{equation}
where $q+s=1$, $\tau$ is a state, and the last blocks are scalar. Zero-probability terms are omitted.

The continuity estimate needed below concerns only the unconditioned dimension. For $0\leq u\leq1$, set
\begin{equation}\label{eq:binary-functions}
h_2(u)\coloneqq-u\log_2u-(1-u)\log_2(1-u),
\qquad
g(u)\coloneqq(1+u)h_2\!\left(\frac{u}{1+u}\right).
\end{equation}
Winter's bound~\cite[Lemma~2]{Winter2016} states that, if $\frac12\norm{\omega_{BE}-\tau_{BE}}_1\leq u\leq1$, then
\begin{equation}\label{eq:continuity}
\left|H(B|E)_\omega-H(B|E)_\tau\right|
\leq2u\log_2d_B+g(u).
\end{equation}
Both $h_2$ and $g$ vanish at zero. We also use the conditional-entropy bounds $-\log_2d_B\leq H(B|E)\leq\log_2d_B$ from~\cite[Theorem~11.5.1, Eq.~(11.59)]{Wilde2017}.

For $p,q\in[0,1]$, binary relative entropy is defined as
\begin{equation}\label{eq:binary-relative-entropy}
\Dbin(p\|q)\coloneqq p\log_2\frac pq+(1-p)\log_2\frac{1-p}{1-q}.
\end{equation}
A term with zero weight is omitted, and a term with positive weight and zero denominator is $+\infty$. In particular, $\Dbin(0\|0)=\Dbin(1\|1)=0$. For $t,r\geq0$ with $t+r>0$, expanding~\eqref{eq:binary-relative-entropy} gives
\begin{equation}\label{eq:binary-normalization}
\Dbin\!\left(p\middle\|\frac{t}{t+r}\right)-\log_2(t+r)
=-h_2(p)-p\log_2t-(1-p)\log_2r.
\end{equation}
The subtraction accounts for the normalization of $(t,r)$ into a probability distribution. We retain it because the partial-transpose norms used below need not sum to one.

\subsection{PPT channels and distillation}
We now specify the operations, target, and error criterion in the converse. Deterministic protocols always produce an output, while heralded protocols may declare failure and are assessed by their expected yield.

Fix orthonormal bases of $A$ and $B$. Partial transposition on $B$ is denoted by $T_B$ and is defined by linear extension of
\begin{equation}\label{eq:partial-transpose}
T_B(\ket a\bra{a'}\otimes\ket b\bra{b'})
=\ket a\bra{a'}\otimes\ket{b'}\bra b.
\end{equation}
A full transpose is denoted by a superscript $\mathsf T$. A channel $\Lambda\colon AB\to A'B'$ is called completely PPT preserving if
\begin{equation}\label{eq:ppt-channel}
\widetilde\Lambda\coloneqq T_{B'}\circ\Lambda\circ T_B
\end{equation}
is completely positive. It is then also trace preserving. All references to PPT channels or PPT distillation below use this definition, rather than the broader condition of only sending PPT states to PPT states. LOCC channels are included~\cite{Rains2001}.

The ideal target of Schmidt rank $M$ is
\begin{equation}\label{eq:phi}
\ket{\Phi^M}_{A'B'}\coloneqq\frac1{\sqrt M}\sum_{j=1}^M\ket j_{A'}\ket j_{B'},
\qquad
\Phi^M_{A'B'}\coloneqq\proj{\Phi^M}_{A'B'}.
\end{equation}
Both target systems have dimension $M$. Entanglement is measured in ebits, with one ebit equal to the entanglement of a maximally entangled qubit pair. The one-shot PPT distillable entanglement at error $0\leq\varepsilon<1$ is defined as
\begin{equation}\label{eq:one-shot-definition}
\ED^{(1),\varepsilon}(\rho)\coloneqq
\sup\left\{\log_2M:
\begin{array}{l}
M\in\mathbb N,\ \Lambda\text{ is a PPT channel},\\
\Tr[\Phi^M\Lambda(\rho)]\geq1-\varepsilon
\end{array}\right\}.
\end{equation}
There is no initially supplied entangled target or catalyst. All processing is included in the channel $\Lambda$.

A heralded protocol consists of a two-outcome PPT instrument $(\cN_s,\cN_f)$ from $AB$ to $A'B'$, where both output systems have dimension $M$. Each transformation and its partial-transpose conjugate is completely positive, and $\cN_s+\cN_f$ is trace preserving. The success outcome is recorded in a classical flag available to both parties. With $p=\Tr[\cN_s(\rho)]$, the expected yield is $p\log_2M$. The one-shot expected-yield PPT distillable entanglement is defined as
\begin{equation}\label{eq:probabilistic-definition}
\EPD^{(1),\varepsilon}(\rho)\coloneqq
\sup\left\{p\log_2M:
\begin{array}{l}
M\in\mathbb N,\ (\cN_s,\cN_f)\text{ is a PPT instrument},\\
d_{A'}=d_{B'}=M,\quad p=\Tr[\cN_s(\rho)],\\
\Tr[\Phi^M\cN_s(\rho)]\geq p(1-\varepsilon)
\end{array}\right\}.
\end{equation}
Here $0\leq\varepsilon<1$. For $p>0$, the last constraint says that $\cN_s(\rho)/p$ has fidelity at least $1-\varepsilon$ to $\Phi^M$. For $p=0$, the constraint holds and the yield is zero, without defining a conditional state. We adopt the expected-yield and conditional-fidelity conventions of~\cite[Section~IV-A]{EisertWilde2022} and~\cite[Section~VI-A]{MurrayEtAl2026}, with LOCC instruments replaced here by PPT instruments.

For the asymptotic quantities $\ED(\rho)$ and $\EPD(\rho)$, allow protocols on $\rho^{\otimes n}$ with errors $\varepsilon_n\to0$. A deterministic rate $R$ is achievable if $\liminf_n n^{-1}\log_2M_n\geq R$; a heralded rate is achievable if $\liminf_n n^{-1}p_n\log_2M_n\geq R$. The two quantities are the respective suprema of achievable rates. No assumption that $p_n\to1$ is made for the heralded quantity. This expected-yield convention is essential to its interpretation.

\section{Filtering and conditional mutual information}\label{sec:filtering}
The main difficulty is to control an operator on $AB$ while allowing arbitrary correlations with $E$. We compare two completely positive transformations, and the comparison remains valid after an identity channel on $E$ is added. Relative-entropy data processing then turns the operator inequality into an entropy inequality. We first treat a Hermitian filter that fixes the state, derive the tempered-negativity bound, and then quantify the effect of a small rejection probability for positive effects.

\subsection{A completely positive comparison}
Complete positivity lets us compare transformations on $A$ while retaining correlations with a conditioning system $E$.

For a Hermitian operator $Q_{AB}$, define
\begin{equation}\label{eq:comparison-transformations}
\cM_Q(X_A)\coloneqq\Tr_A[Q_{AB}(X_A\otimes I_B)Q_{AB}],
\qquad
\mathcal D(X_A)\coloneqq(\Tr X_A)I_B.
\end{equation}
These transformations are completely positive, but need not preserve trace. We will show that a multiple of $\mathcal D$ dominates $\cM_Q$ in completely positive order.

\begin{lemma}[Comparison with a trace-and-prepare transformation]\label{lem:cp-comparison}
Let $Q_{AB}$ be Hermitian on finite-dimensional systems and set $t\coloneqq\norm{T_B(Q_{AB})}$. For the transformations in~\eqref{eq:comparison-transformations}, $t^2\mathcal D-\cM_Q$ is completely positive. Consequently, for every auxiliary system $E$ and every positive semidefinite operator $\xi_{AE}$,
\begin{equation}\label{eq:cp-comparison}
(\cM_Q\otimes\id_E)(\xi_{AE})
\leq t^2 I_B\otimes\xi_E,
\qquad \xi_E\coloneqq\Tr_A[\xi_{AE}].
\end{equation}
\end{lemma}
\begin{proof}
We compute the Choi operator in the unnormalized convention
\begin{equation}\label{eq:choi}
J(\cM_Q)\coloneqq\sum_{a,a'}\ket a\bra{a'}\otimes\cM_Q(\ket a\bra{a'}).
\end{equation}
The first factor in~\eqref{eq:choi} is a copy of the input system $A$. The Choi criterion says that a linear transformation is completely positive if and only if this operator is positive semidefinite~\cite{Choi1975}. Its matrix elements satisfy
\begin{align}
\bra{ab}J(\cM_Q)\ket{a'b'}
&=\sum_{c,r}\bra{cb}Q\ket{ar}\bra{a'r}Q\ket{cb'}\label{eq:choi-first}\\
&=\sum_{c,r}\bra{a'b'}T_B(Q)\ket{cr}\bra{cr}T_B(Q)\ket{ab}\label{eq:choi-second}\\
&=\bra{a'b'}[T_B(Q)]^2\ket{ab}.\label{eq:choi-third}
\end{align}
Equation~\eqref{eq:choi-first} follows by expanding the partial trace in the basis $\{\ket c\}$ of $A$ and inserting the basis $\{\ket r\}$ of $B$. Equation~\eqref{eq:choi-second} uses $\bra{ab}T_B(Q)\ket{a'b'}=\bra{ab'}Q\ket{a'b}$, which follows from~\eqref{eq:partial-transpose}, and interchanges two scalar factors. Equation~\eqref{eq:choi-third} follows by summing the identity resolution $\sum_{c,r}\ket{cr}\bra{cr}=I_{AB}$. Thus
\begin{equation}\label{eq:choi-identity}
J(\cM_Q)=\big(T_B(Q)^2\big)^{\mathsf T}.
\end{equation}
Since $T_B(Q)$ is Hermitian, $0\leq(T_B(Q))^2\leq t^2I_{AB}$. Full transposition preserves positive semidefinite order, and $J(\mathcal D)=I_{AB}$. Hence
\begin{equation}\label{eq:choi-order}
0\leq J(\cM_Q)\leq t^2J(\mathcal D).
\end{equation}
By the Choi criterion, $t^2\mathcal D-\cM_Q$ is completely positive. Apply this transformation tensored with $\id_E$ to $\xi_{AE}\geq0$ to obtain~\eqref{eq:cp-comparison}.
\end{proof}

The square in~\eqref{eq:choi-identity} is responsible for the factor $1/2$ in the eventual conditional-mutual-information bound. Complete positivity, rather than positivity alone, is what allows an arbitrary quantum conditioning system.

\subsection{A Hermitian filter that fixes the state}
We begin with a filter that leaves the input state unchanged. A positive effect with unit acceptance is one example. The proof also permits negative eigenvalues of the filter amplitude, a freedom that will give the tempered-negativity bound and the exact values in Proposition~\ref{prop:pair-mixtures}.

The filter used below has a Hermitian amplitude $Q$, so its success effect is $Q^2$. A Hermitian contraction satisfies $-I\leq Q\leq I$, which ensures $0\leq Q^2\leq I$ even when $Q$ itself is not positive semidefinite. This choice makes Lemma~\ref{lem:cp-comparison} express the comparison constant in terms of $\norm{T_B(Q)}$. We keep a scalar failure output to make it a channel. For a Hermitian contraction $Q_{AB}$, define
\begin{equation}\label{eq:filter-channel}
\cF_Q(Z_{ABE})\coloneqq
\Tr_A[(Q\otimes I_E)Z(Q\otimes I_E)]
\ \oplus\ \Tr[((I-Q^2)\otimes I_E)Z].
\end{equation}
The first summand is an operator on $BE$, and the second is a scalar in an orthogonal one-dimensional space. Both transformations are completely positive, and their traces sum to $\Tr Z$. This channel is a mathematical device for applying data processing; it is not a proposed local or PPT operation.

\begin{theorem}[A Hermitian contraction that fixes the input]\label{thm:accepting}
Let $\rho_{AB}$ be a finite-dimensional state and let $Q_{AB}=Q_{AB}^\dagger$ satisfy $-I_{AB}\leq Q_{AB}\leq I_{AB}$ and $\Tr[Q_{AB}\rho_{AB}]=1$. Every finite-dimensional extension $\omega_{ABE}$ of $\rho_{AB}$ satisfies
\begin{equation}\label{eq:accepting-cmi}
-\log_2\norm{T_B(Q_{AB})}
\leq\frac12 I(A;B|E)_\omega.
\end{equation}
The left side of~\eqref{eq:accepting-cmi} also lower bounds $\Esq(A;B)_\rho$, as defined in~\eqref{eq:squashed}.
\end{theorem}
\begin{proof}
The strategy is to apply the same filtering channel to $\omega_{ABE}$ and to the comparison operator $\omega_{AE}\otimes I_B$. This comparison produces the initial entropy $-H(B|AE)_\omega$ and the final entropy $-H(B|E)_\omega$, whose difference gives conditional mutual information. The state is unchanged on success, while Lemma~\ref{lem:cp-comparison} bounds the filtered comparison.

Since $(I-Q)\otimes I_E$ is positive semidefinite and has zero expectation in $\omega$,
\begin{equation}\label{eq:accepting-support}
\Tr[((I-Q)\otimes I_E)\omega]=0
\quad\Longrightarrow\quad
((I-Q)^{1/2}\otimes I_E)\sqrt{\omega}=0.
\end{equation}
Multiplying the last identity shows $(Q\otimes I_E)\omega=\omega=\omega(Q\otimes I_E)$. Thus $\cF_Q(\omega)=\omega_{BE}\oplus0$.

Set $X_{ABE}\coloneqq\omega_{AE}\otimes I_B$, with the factors in $ABE$ order, and set $t\coloneqq\norm{T_B(Q)}$. The successful comparison output is
\begin{equation}\label{eq:comparison-output}
Y_{BE}\coloneqq\Tr_A[(Q\otimes I_E)X(Q\otimes I_E)]
=(\cM_Q\otimes\id_E)(\omega_{AE})
\leq t^2 I_B\otimes\omega_E.
\end{equation}
Write $\cF_Q(X)=Y_{BE}\oplus r$, where $r=\Tr[((I-Q^2)\otimes I_E)X]\geq0$ is the scalar failure output. Consequently,
\begin{align}
-H(B|AE)_\omega
&=D(\omega_{ABE}\|X_{ABE})\label{eq:exact-dpi-one}\\
&\geq D(\omega_{BE}\|Y_{BE})\label{eq:exact-dpi-two}\\
&\geq D(\omega_{BE}\|t^2 I_B\otimes\omega_E)\label{eq:exact-dpi-three}\\
&=-H(B|E)_\omega-2\log_2t.\label{eq:exact-dpi-four}
\end{align}
Equation~\eqref{eq:exact-dpi-one} follows by expanding~\eqref{eq:relative-entropy}. Equation~\eqref{eq:exact-dpi-two} follows from data processing under~\eqref{eq:filter-channel}; the scalar output of the state is zero. Equation~\eqref{eq:exact-dpi-three} follows from~\eqref{eq:comparison-output} and operator monotonicity of the logarithm: $0<X\leq Y$ implies $\log_2X\leq\log_2Y$. Equation~\eqref{eq:exact-dpi-four} follows by expanding relative entropy again.

These relative entropies are well defined even for singular marginals. The support of $\omega_{ABE}$ lies in $\supp\omega_{AE}\otimes B$, so the first relative entropy is finite. Data processing gives the required output support inclusion. The logarithmic comparison can also be obtained with strictly positive regularizations and then by a limit. Rearranging~\eqref{eq:exact-dpi-four} proves~\eqref{eq:accepting-cmi}; infimizing over extensions proves the squashed-entanglement assertion.
\end{proof}

Figure~\ref{fig:filter} displays the two inputs to this argument. In particular, the conditioning system belongs to the proof, not to either laboratory's available resources.
\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
\node[anchor=east] (state) at (2.1,2.2) {$\omega_{ABE}$};
\node[anchor=east] (reference) at (2.1,0.5) {$X=\omega_{AE}\otimes I_B$};
\node[draw,rounded corners=2pt,fill=pale,minimum width=1.4cm,minimum height=0.8cm] (statefilter) at (3.6,2.2) {$\mathcal F_Q$};
\node[draw,rounded corners=2pt,fill=pale,minimum width=1.4cm,minimum height=0.8cm] (referencefilter) at (3.6,0.5) {$\mathcal F_Q$};
\draw[->,thick] (state.east)--(statefilter.west);
\draw[->,thick] (reference.east)--(referencefilter.west);
\draw[->,thick] (statefilter.east)--(5.05,2.2);
\draw[->,thick] (referencefilter.east)--(5.05,0.5);
\node[anchor=west] at (5.05,2.2) {$\omega_{BE}\ \oplus\ 0$};
\node[anchor=west] at (5.05,0.5) {$Y_{BE}\ \oplus\ r$};
\node[anchor=west,text=retain] at (5.05,-0.25) {$Y_{BE}\leq t^2 I_B\otimes\omega_E$};
\node[anchor=west] at (0,3.2) {State and comparison};
\node[anchor=west] at (5.05,3.2) {Success and scalar failure};
\node[anchor=west,text=retain] at (0,-1.0)
 {$D(\omega_{ABE}\|X)\ \geq\ D(\omega_{BE}\|Y_{BE})$};
\end{tikzpicture}
\caption{The relative-entropy comparison for a Hermitian contraction $Q$ with $\Tr[Q\rho]=1$. The same mathematical channel $\cF_Q$ acts on the state and the comparison operator. The identity action of $Q$ on the state's support leaves $\omega_{BE}$ in the successful output. Complete positivity bounds the corresponding output $Y_{BE}$ of the comparison by $t^2I_B\otimes\omega_E$, where $t=\norm{T_B(Q)}$. The scalar $r=\Tr[((I-Q^2)\otimes I_E)X]$ is the failure output of the comparison. The lower line states data processing; the operator inequality on the right supplies the next step in the proof. This is a proof diagram, not a physical protocol.}
\label{fig:filter}
\end{figure}

\subsection{A computable lower bound}\label{sec:tempered}
Theorem~\ref{thm:accepting} controls every extension of the input state using one operator on $AB$. We now optimize this operator through an existing semidefinite program. The resulting bound is useful when the state's support admits a Hermitian contraction with a small partial-transpose norm.

The tempered negativity of Lami and Regula and its logarithm are defined as~\cite[Eqs.~(11)--(13)]{LamiRegula2023}
\begin{align}
\Nt(\rho)&\coloneqq
\sup\left\{\Tr[X\rho]:
\begin{array}{l}
X=X^\dagger,\quad \norm{T_B(X)}\leq1,\\
\norm{X}=\Tr[X\rho]
\end{array}\right\},\label{eq:tempered-definition}\\
\Et(\rho)&\coloneqq\log_2\Nt(\rho).\label{eq:tempered-log}
\end{align}
The last constraint says that the state is supported on the eigenspace of $X$ with eigenvalue $\norm{X}$. It can be written as
\begin{equation}\label{eq:tempered-sdp}
-(\Tr[X\rho])I\leq X\leq(\Tr[X\rho])I.
\end{equation}
Indeed,~\eqref{eq:tempered-sdp} gives $\norm{X}\leq\Tr[X\rho]$, while the reverse inequality holds for every state and Hermitian $X$. Together with $-I\leq T_B(X)\leq I$, these are affine positive semidefinite constraints. Maximizing the linear functional $\Tr[X\rho]$ is therefore a semidefinite program, as established in~\cite{LamiRegula2023}.

\begin{corollary}[Tempered logarithmic negativity]\label{cor:tempered}
For every finite-dimensional bipartite state $\rho_{AB}$, the quantities defined in~\eqref{eq:squashed} and~\eqref{eq:tempered-log} satisfy
\begin{equation}\label{eq:tempered-squashed}
\Et(\rho)\leq\Esq(A;B)_\rho.
\end{equation}
More generally, for every positive integer $n$,
\begin{equation}\label{eq:tempered-copies}
\frac1n\Et(\rho^{\otimes n})\leq\Esq(\rho).
\end{equation}
\end{corollary}
\begin{proof}
We rescale a feasible operator in~\eqref{eq:tempered-definition} to apply Theorem~\ref{thm:accepting}. The choice $X=I$ has value one, so it suffices to consider feasible $X$ with $a\coloneqq\Tr[X\rho]=\norm{X}\geq1$. Set $Q=X/a$. Then $Q$ is a Hermitian contraction, $\Tr[Q\rho]=1$, and $\norm{T_B(Q)}\leq1/a$. Consequently,
\begin{equation}\label{eq:tempered-proof}
\log_2a\leq-\log_2\norm{T_B(Q)}\leq\Esq(\rho).
\end{equation}
Taking the supremum over feasible $X$ proves~\eqref{eq:tempered-squashed}; no optimizer is required. Apply~\eqref{eq:tempered-squashed} to $\rho^{\otimes n}$ and use additivity~\eqref{eq:additivity} to obtain~\eqref{eq:tempered-copies}.
\end{proof}

Lami and Regula proved that $\Et$ lower bounds the LOCC entanglement cost~\cite[Theorem~S7 and Remark~S8]{LamiRegula2023}. Equation~\eqref{eq:tempered-squashed} adds a comparison with squashed entanglement itself; the separate facts that both quantities lower bound cost do not imply this ordering. The bound is determined by the support condition on $X$. For full-rank $\rho$, that condition forces $X=aI$, and the partial-transpose constraint gives $a\leq1$, so $\Et(\rho)=0$. It also vanishes on PPT states, since
$\Tr[X\rho]=\Tr[T_B(X)T_B(\rho)]\leq1$ for every feasible $X$ when $T_B(\rho)$ is a state. Proposition~\ref{prop:pair-mixtures} will give mixed states for which~\eqref{eq:tempered-squashed} is exact.

\subsection{An effect with small rejection probability}
We now return to positive effects $0\leq Q\leq I$. To use typical tests in Theorem~\ref{thm:binary}, we need a version of~\eqref{eq:accepting-cmi} when acceptance approaches, but does not equal, one. Lemma~\ref{lem:robust} keeps track of the failed filter output. Its dependence on the physical dimension will disappear after applying it to auxiliary copies. Positivity is used below through $Q^2\leq Q$; this approximate-acceptance statement is not asserted for general Hermitian contractions.

\begin{lemma}[Robust filtering estimate]\label{lem:robust}
Let $\rho_{AB}$ be a finite-dimensional state, let $0\leq Q_{AB}\leq I_{AB}$, and suppose
\begin{equation}\label{eq:robust-parameters}
q\coloneqq\Tr[Q^2\rho]>0,\qquad
s\coloneqq1-q,\qquad
t\coloneqq\norm{T_B(Q)},\qquad d_*\coloneqq\min\{d_A,d_B\}.
\end{equation}
Every extension $\omega_{ABE}$ of $\rho_{AB}$ satisfies
\begin{equation}\label{eq:robust-cmi}
-q\log_2t-(\sqrt{s}+s)\log_2d_*
-\frac12\big[h_2(s)+g(\sqrt{s})\big]
\leq\frac12I(A;B|E)_\omega,
\end{equation}
where $h_2$ and $g$ are defined in~\eqref{eq:binary-functions}.
\end{lemma}
\begin{proof}
We repeat the relative-entropy comparison for the successful output, then use gentle measurement and conditional-entropy continuity to compare it with the original state. Define the normalized successful filter output, and separately denote the acceptance probability of the effect $Q$ by $f$:
\begin{equation}\label{eq:filtered-state}
\tau_{ABE}\coloneqq\frac{(Q\otimes I_E)\omega(Q\otimes I_E)}{q},
\qquad f\coloneqq\Tr[Q\rho].
\end{equation}
The filter~\eqref{eq:filter-channel} sends $\omega$ to $q\tau_{BE}\oplus s$ and sends $X=\omega_{AE}\otimes I_B$ to $Y_{BE}\oplus r$. Lemma~\ref{lem:cp-comparison} gives $Y\leq t^2I_B\otimes\omega_E$, and
\begin{equation}\label{eq:failure-trace}
r=\Tr[((I-Q^2)\otimes I_E)X]\leq\Tr X=d_B.
\end{equation}
Using data processing and~\eqref{eq:block-relative}, we obtain
\begin{align}
-H(B|AE)_\omega
&\geq qD(\tau_{BE}\|Y)+q\log_2q+s\log_2s-s\log_2r\label{eq:robust-dpi-one}\\
&\geq qD(\tau_{BE}\|t^2I_B\otimes\omega_E)-h_2(s)-s\log_2d_B\label{eq:robust-dpi-two}\\
&=q\big[-H(B|E)_\tau+D(\tau_E\|\omega_E)-2\log_2t\big]
-h_2(s)-s\log_2d_B\label{eq:robust-dpi-three}\\
&\geq-qH(B|E)_\tau-2q\log_2t-h_2(s)-s\log_2d_B.\label{eq:robust-dpi-four}
\end{align}
Equation~\eqref{eq:robust-dpi-two} follows from logarithmic monotonicity and~\eqref{eq:failure-trace}. Equation~\eqref{eq:robust-dpi-three} follows by adding and subtracting $\Tr[\tau_E\log_2\tau_E]$. Equation~\eqref{eq:robust-dpi-four} follows from nonnegativity of relative entropy between states. Support conditions follow as in the proof of Theorem~\ref{thm:accepting}; if $s>0$, data processing also ensures $r>0$.

It remains to compare the conditional entropies of $\tau$ and $\omega$. We use the purification argument for gentle measurement~\cite[Lemma~9.4.1]{Wilde2017}, keeping track of both $f$ and $q$. Choose a purification $\ket\psi$ of $\omega$. A purification of $\tau$ is $(Q\otimes I)\ket\psi/\sqrt q$, whose overlap with $\ket\psi$ is $f/\sqrt q$. Since $Q^2\leq Q$ and the variance of $Q$ in $\rho$ is nonnegative,
\begin{equation}\label{eq:filter-probabilities}
f^2\leq q\leq f.
\end{equation}
The normalized trace distance between the two pure states is $\sqrt{1-f^2/q}$. Partial trace cannot increase it, so
\begin{equation}\label{eq:gentle-filter}
\frac12\norm{\omega_{BE}-\tau_{BE}}_1
\leq\sqrt{1-f^2/q}\leq\sqrt{1-q}=\sqrt s.
\end{equation}
The last inequality uses $f\geq q$. Combining~\eqref{eq:continuity} with $H(B|E)_\tau\geq-\log_2d_B$ gives
\begin{align}
H(B|E)_\omega-qH(B|E)_\tau
&=H(B|E)_\omega-H(B|E)_\tau+sH(B|E)_\tau\label{eq:robust-entropy-one}\\
&\geq-(2\sqrt s+s)\log_2d_B-g(\sqrt s).\label{eq:robust-entropy-two}
\end{align}
Add $H(B|E)_\omega$ to~\eqref{eq:robust-dpi-four}, use~\eqref{eq:robust-entropy-two}, and divide by two. This proves~\eqref{eq:robust-cmi} with $d_B$. Interchanging $A$ and $B$ proves it with $d_A$, because $T_A(Q)=(T_B(Q))^{\mathsf T}$ has the same operator norm. We may therefore take $d_*=\min\{d_A,d_B\}$.
\end{proof}

The quantity $q$ in~\eqref{eq:robust-parameters} is the filter success probability, whereas $f$ in~\eqref{eq:filtered-state} is the acceptance probability of the effect. Equation~\eqref{eq:filter-probabilities} implies that $f\to1$ gives $q\to1$, uniformly over all extensions of the same input. This implication is used in the proof of Theorem~\ref{thm:binary}.
\section{A binary-test lower bound}\label{sec:binary}
The robust estimate~\eqref{eq:robust-cmi} contains a physical dimension factor. We now remove it by applying a binary test to auxiliary copies and accepting the typical outcome strings. Their total probability approaches one, while the partial-transpose norm of the resulting effect has an exponent determined by the original binary probabilities. Theorem~\ref{thm:binary} expresses the resulting bound through binary relative entropy for one state and one test. The auxiliary copy number is only a proof device.

\begin{theorem}[Binary tests and conditional mutual information]\label{thm:binary}
Let $\rho_{AB}$ be a finite-dimensional state and let $0\leq Q_{AB}\leq I_{AB}$. Define
\begin{equation}\label{eq:binary-parameters}
p\coloneqq\Tr[Q\rho],\qquad
t\coloneqq\norm{T_B(Q)},\qquad
r\coloneqq\norm{T_B(I-Q)}.
\end{equation}
Every extension $\omega_{ABE}$ of $\rho_{AB}$ satisfies
\begin{equation}\label{eq:binary-cmi}
\Dbin\!\left(p\middle\|\frac{t}{t+r}\right)-\log_2(t+r)
\leq\frac12 I(A;B|E)_\omega.
\end{equation}
The left side of~\eqref{eq:binary-cmi} also lower bounds $\Esq(A;B)_\rho$. Binary relative entropy is defined in~\eqref{eq:binary-relative-entropy}, including its endpoint conventions.
\end{theorem}
\begin{proof}
The normalization is always defined, since the triangle inequality gives $1=\norm{T_B(I)}\leq t+r$. If $t=0$, then $Q=0$ and $(p,t,r)=(0,0,1)$. If $r=0$, then $Q=I$ and $(p,t,r)=(1,1,0)$. In either case, the left side of~\eqref{eq:binary-cmi} is zero and the claim follows from nonnegativity of conditional mutual information.

If $p=1$, apply Theorem~\ref{thm:accepting} to $Q$. If $p=0$, apply it to $I-Q$. We may therefore assume $0<p<1$, in which case $t,r>0$.

Fix an extension $\omega_{ABE}$ and a tolerance $\delta>0$. Set $Q_0=Q$ and $Q_1=I-Q$. For an integer $N\geq1$ and a binary string $x^N$, let $k(x^N)$ be its number of zeros, and define
\begin{equation}\label{eq:typical-set}
\mathcal T_{N,\delta}\coloneqq
\{x^N:|k(x^N)/N-p|\leq\delta\},
\qquad
S_{N,\delta}\coloneqq
\sum_{x^N\in\mathcal T_{N,\delta}}\bigotimes_{i=1}^N Q_{x_i}.
\end{equation}
The products in this sum are effects of a POVM, since their sum over all strings is $(Q_0+Q_1)^{\otimes N}=I$. Thus $0\leq S_{N,\delta}\leq I$. On $\rho^{\otimes N}$, the probability of a string with $k$ zeros is $p^k(1-p)^{N-k}$. It follows that
\begin{equation}\label{eq:typical-acceptance}
f_N\coloneqq\Tr[S_{N,\delta}\rho^{\otimes N}]
=\Pr\{|K_N/N-p|\leq\delta\}\longrightarrow1,
\end{equation}
where $K_N$ is binomial with parameters $N,p$. For example, Chebyshev's inequality gives $1-f_N\leq p(1-p)/(N\delta^2)$. For all sufficiently large $N$, $f_N>0$. We restrict the rest of the argument to these $N$, so $S_{N,\delta}\ne0$ and its partial-transpose norm is positive.

The partial transpose acts separately on each copy. The triangle inequality and tensor-product multiplicativity of the operator norm therefore give
\begin{equation}\label{eq:typical-norm}
\norm{T_{B^N}(S_{N,\delta})}
\leq\sum_{\substack{0\leq k\leq N\\|k/N-p|\leq\delta}}
\binom Nk\,t^k r^{N-k}.
\end{equation}
For $x=k/N$, the inequality
$1\geq\binom Nk x^k(1-x)^{N-k}$ implies $\binom Nk\leq2^{Nh_2(x)}$; at $k=0,N$, both sides equal one. There are at most $N+1$ possible values of $k$. Hence, defining
\begin{equation}\label{eq:type-exponent}
\ell_\delta\coloneqq
\sup_{\substack{x\in[0,1]\\|x-p|\leq\delta}}
\{h_2(x)+x\log_2t+(1-x)\log_2r\},
\end{equation}
we have
\begin{equation}\label{eq:typical-exponent}
\frac1N\log_2\norm{T_{B^N}(S_{N,\delta})}
\leq\ell_\delta+\frac{\log_2(N+1)}{N}.
\end{equation}

Set $q_N=\Tr[S_{N,\delta}^2\rho^{\otimes N}]$ and $s_N=1-q_N$. Equation~\eqref{eq:filter-probabilities} gives $q_N\geq f_N^2>0$, so Lemma~\ref{lem:robust} applies to $S_{N,\delta}$ and the fixed extension $\omega^{\otimes N}$. Equations~\eqref{eq:filter-probabilities} and~\eqref{eq:typical-acceptance} give $q_N\to1$ and $s_N\to0$. Conditional mutual information is additive on this product extension, and the smaller local dimension is $d_*^N$. Dividing~\eqref{eq:robust-cmi} by $N$ and using~\eqref{eq:typical-exponent} gives
\begin{align}
\frac12 I(A;B|E)_\omega
\geq{}&
-q_N\left(\ell_\delta+\frac{\log_2(N+1)}{N}\right)
-(\sqrt{s_N}+s_N)\log_2d_*\nonumber\\
&-\frac{h_2(s_N)+g(\sqrt{s_N})}{2N}.
\label{eq:binary-limit}
\end{align}
For each fixed $\delta$, let $N\to\infty$. The right side converges to $-\ell_\delta$. Then let $\delta\downarrow0$. Continuity of the scalar function in~\eqref{eq:type-exponent} gives
$\ell_\delta\to h_2(p)+p\log_2t+(1-p)\log_2r$.
Using the identity~\eqref{eq:binary-normalization} now gives~\eqref{eq:binary-cmi}. The same bound holds for every extension, so taking the infimum gives the assertion about squashed entanglement.
\end{proof}

In the resulting exponent, $h_2(p)$ accounts for the number of typical strings, while $p\log_2t+(1-p)\log_2r$ accounts for the norm of each product effect. The order of the limits is explicit: first $N\to\infty$ at fixed $\delta$, then $\delta\downarrow0$. No limit is interchanged with the squashing infimum. The proof works on one fixed product extension and therefore only uses additivity of conditional mutual information.

By~\eqref{eq:binary-normalization}, the left side of~\eqref{eq:binary-cmi} equals $p\log_2(p/t)+(1-p)\log_2((1-p)/r)$. This is Lami's measurement expression for the binary POVM $(Q,I-Q)$~\cite[Eq.~(9)]{Lami2026}, extending Rains's projective-test construction~\cite[Theorem~6.4]{Rains2001}.

Lami's Lemma~11~\cite[Eqs.~(76)--(77)]{Lami2026} gives a conditional bound for the quadratic functional defined in his Eq.~(11). His Theorem~2 requires a quadratic-form inequality for every tensor power and every auxiliary operator~\cite[Eqs.~(12)--(14)]{Lami2026}. To obtain a squashed-entanglement converse from that framework, one would still need an admissible choice whose conditional expression is bounded by one half of ordinary conditional mutual information for each extension. Here the completely positive comparison~\eqref{eq:cp-comparison} and Umegaki data processing establish~\eqref{eq:binary-cmi} directly.
\section{Non-asymptotic and asymptotic PPT distillation}\label{sec:distillation}
We now use the binary inequality~\eqref{eq:binary-cmi} to bound the entanglement that a PPT protocol can distill. Theorem~\ref{thm:one-shot} treats a deterministic output, Corollary~\ref{cor:probabilistic} permits heralded success, and Theorem~\ref{thm:asymptotic} derives the asymptotic rates from their finite-error bounds. The input in the first two statements is an arbitrary finite-dimensional state; independent copies enter only in the last statement.

\subsection{The one-shot converse}
Our goal is to bound the target rank $M$ of a single protocol in terms of the input squashed entanglement and its allowed error. The proof turns the output test $\Phi^M$ into an input effect by applying the channel adjoint. Its acceptance probability is the output fidelity, while complete PPT preservation controls its partial-transpose norm. Theorem~\ref{thm:binary} then gives the desired bound without an input-dimension penalty.

For the target~\eqref{eq:phi}, $T_{B'}(\Phi^M)=F_M/M$, where the swap operator satisfies $F_M\ket i\ket j=\ket j\ket i$. The operator $F_M/M$ has eigenvalues $1/M$ and $-1/M$ when $M\geq2$. This two-sided operator bound is preserved when the test is pulled back through the adjoint of the conjugated channel~\eqref{eq:ppt-channel}.

\begin{theorem}[One-shot PPT distillation]\label{thm:one-shot}
Let $\rho_{AB}$ be a finite-dimensional state, let $\Lambda\colon AB\to A'B'$ be a completely PPT-preserving channel as in~\eqref{eq:ppt-channel}, and suppose $d_{A'}=d_{B'}=M$ and
\begin{equation}\label{eq:target-fidelity}
\Tr[\Phi^M_{A'B'}\Lambda(\rho_{AB})]\geq1-\varepsilon,
\qquad 0\leq\varepsilon<1.
\end{equation}
Then
\begin{equation}\label{eq:main-finite-error}
\log_2M-h_2(\varepsilon)-\varepsilon\log_2(M+1)
\leq\Esq(A;B)_\rho.
\end{equation}
Consequently, the quantity in~\eqref{eq:one-shot-definition} satisfies
\begin{equation}\label{eq:one-shot-upper}
\ED^{(1),\varepsilon}(\rho)
\leq\frac{\Esq(\rho)+h_2(\varepsilon)+\varepsilon\log_2(3/2)}
{1-\varepsilon}.
\end{equation}
\end{theorem}
\begin{proof}
For $M=1$, both assertions follow from $\Esq(\rho)\geq0$. Suppose $M\geq2$, and set
\begin{equation}\label{eq:pulled-test}
Q_0\coloneqq\Lambda^\dagger(\Phi^M),\qquad f\coloneqq\Tr[Q_0\rho].
\end{equation}
The adjoint is unital and completely positive, so $0\leq Q_0\leq I$. Partial-transpose conjugation gives
\begin{equation}\label{eq:pulled-transpose}
T_B(Q_0)=\widetilde\Lambda^\dagger\big(T_{B'}(\Phi^M)\big)
=\widetilde\Lambda^\dagger(F_M/M).
\end{equation}
Since $-I/M\leq F_M/M\leq I/M$ and $\widetilde\Lambda^\dagger$ is positive and unital,
\begin{equation}\label{eq:ppt-test-constraint}
-I/M\leq T_B(Q_0)\leq I/M.
\end{equation}
These are the usual Rains test constraints~\cite[Theorem~3.1]{Rains2001}.

The acceptance probability may exceed $1-\varepsilon$. To use precisely the prescribed error, set
\begin{equation}\label{eq:rescaled-test}
Q\coloneqq\frac{1-\varepsilon}{f}\,Q_0.
\end{equation}
Here $f=\Tr[Q_0\rho]=\Tr[\Phi^M\Lambda(\rho)]$ is the fidelity defined in~\eqref{eq:pulled-test}. Since $f\geq1-\varepsilon>0$, the rescaling gives $0\leq Q\leq I$, $\Tr[Q\rho]=1-\varepsilon$, and $t\coloneqq\norm{T_B(Q)}\leq1/M$. Also,
\begin{equation}\label{eq:complement-norm}
r\coloneqq\norm{T_B(I-Q)}
=\norm{I-T_B(Q)}\leq1+t\leq1+1/M.
\end{equation}
Applying Theorem~\ref{thm:binary} and expanding its left side by~\eqref{eq:binary-normalization} gives
\begin{align}
\Esq(\rho)
&\geq-h_2(\varepsilon)-(1-\varepsilon)\log_2t-\varepsilon\log_2r\label{eq:one-shot-proof-one}\\
&\geq(1-\varepsilon)\log_2M-h_2(\varepsilon)
-\varepsilon\log_2(1+1/M)\label{eq:one-shot-proof-two}\\
&=\log_2M-h_2(\varepsilon)-\varepsilon\log_2(M+1).
\label{eq:one-shot-proof-three}
\end{align}
This proves~\eqref{eq:main-finite-error} for the full stated error interval. Rearranging~\eqref{eq:one-shot-proof-two}, using $1+1/M\leq3/2$, and taking the supremum over protocols proves~\eqref{eq:one-shot-upper}.
\end{proof}

The factor $M+1$ comes from the complement of the maximally entangled test. On the antisymmetric eigenspace of the swap, $I-F_M/M$ has eigenvalue $1+1/M$. For $0\leq\varepsilon\leq1/2$, the same entropy expression appears in Rains's lower bound on isotropic-state PPT distillation~\cite[Theorem~6.1]{Rains2001}. Here it bounds the squashed entanglement of an arbitrary input to a PPT protocol, and the rescaling argument covers every $0\leq\varepsilon<1$.

At zero error, Theorem~\ref{thm:one-shot} gives $\Esq(\rho)\geq\log_2M$. At nonzero error, the sharper protocol-specific form is
\begin{equation}\label{eq:protocol-specific}
(1-\varepsilon)\log_2M
\leq\Esq(\rho)+h_2(\varepsilon)+\varepsilon\log_2(1+1/M).
\end{equation}
Neither this correction nor~\eqref{eq:one-shot-upper} contains an input-dimension factor.

\subsection{Heralded protocols}
We next bound the expected yield in~\eqref{eq:probabilistic-definition}. For a heralded protocol, the effect for passing the target test has acceptance probability equal to the success probability times the conditional fidelity. Applying~\eqref{eq:binary-cmi} to this effect gives a bound uniform in the success probability, which will allow the asymptotic conclusion without assuming that success becomes certain.

\begin{corollary}[Probabilistic approximate distillation]\label{cor:probabilistic}
Let $\rho_{AB}$ be a finite-dimensional state, and let $(\cN_s,\cN_f)$ be a two-outcome PPT instrument in the sense of Section~\ref{sec:preliminaries}. Suppose that $p=\Tr[\cN_s(\rho)]>0$ and that its conditional success output has fidelity at least $1-\varepsilon$ to $\Phi^M$, where $M\geq2$ and $0\leq\varepsilon<1$. Set $a\coloneqq p(1-\varepsilon)$. Then
\begin{equation}\label{eq:probabilistic-specific}
p(1-\varepsilon)\log_2M
\leq\Esq(\rho)+h_2(a)+(1-a)\log_2(1+1/M).
\end{equation}
In particular, the quantity defined in~\eqref{eq:probabilistic-definition} satisfies
\begin{equation}\label{eq:probabilistic-upper}
\EPD^{(1),\varepsilon}(\rho)
\leq\frac{\Esq(\rho)+\log_2(5/2)}{1-\varepsilon}.
\end{equation}
The zero-yield cases $p=0$ or $M=1$ also satisfy~\eqref{eq:probabilistic-upper}.
\end{corollary}
\begin{proof}
Let $f_s=\Tr[\Phi^M\cN_s(\rho)]/p$ be the conditional fidelity and set $Q=(1-\varepsilon)\cN_s^\dagger(\Phi^M)/f_s$. Then $\Tr[Q\rho]=a$ and $0\leq Q\leq I$. Define $\widetilde{\cN}_s\coloneqq T_{B'}\circ\cN_s\circ T_B$. Its adjoint is positive and subunital: its value on $I$ is at most $I$, because the corresponding adjoints for success and failure sum to a unital transformation. Applying this adjoint to $-I/M\leq F_M/M\leq I/M$ and using $(1-\varepsilon)/f_s\leq1$ gives $\norm{T_B(Q)}\leq1/M$. Thus Theorem~\ref{thm:binary} and~\eqref{eq:binary-normalization} give
\begin{equation}\label{eq:probabilistic-proof}
\Esq(\rho)\geq a\log_2M-h_2(a)-(1-a)\log_2(1+1/M),
\end{equation}
which is~\eqref{eq:probabilistic-specific}.

For $c\geq0$, maximizing the concave function $h_2(a)+(1-a)c$ on $[0,1]$ gives
\begin{equation}\label{eq:binary-maximum}
h_2(a)+(1-a)c\leq\log_2(1+2^c).
\end{equation}
Indeed, its derivative vanishes at $a=1/(1+2^c)$, where the right side is attained. With $c=\log_2(1+1/M)$, this maximum is $\log_2(2+1/M)\leq\log_2(5/2)$. Divide~\eqref{eq:probabilistic-specific} by $1-\varepsilon$ and take the supremum.
\end{proof}

The constant in~\eqref{eq:probabilistic-upper} is not asserted to be optimal. Its purpose is to give a bound uniform in both the success probability and the target dimension. In particular, it does not require conditioning on an event whose probability approaches one.

\subsection{Finite blocklength and asymptotic rates}
The finite-error bounds~\eqref{eq:one-shot-upper} and~\eqref{eq:probabilistic-upper} now imply the asymptotic results by additivity. We first state their consequences for each input blocklength and then take the vanishing-error limit. This is the same order of reasoning used for Rains-relative-entropy converses in~\cite{EisertWilde2022,MurrayEtAl2026}, with~\eqref{eq:binary-cmi} supplying the finite-error step here.

\begin{theorem}[Asymptotic PPT-distillation converse]\label{thm:asymptotic}
For every finite-dimensional bipartite state $\rho_{AB}$, the deterministic and expected-yield PPT distillation rates defined in Section~\ref{sec:preliminaries} satisfy
\begin{equation}\label{eq:asymptotic-main}
\ED(\rho)\leq\EPD(\rho)\leq\Esq(A;B)_\rho.
\end{equation}
More explicitly, every deterministic $n$-copy protocol of target rank $M_n$ and infidelity at most $\varepsilon_n<1$ satisfies
\begin{equation}\label{eq:block-deterministic}
\frac1n\log_2M_n\leq \frac{\Esq(\rho)+[h_2(\varepsilon_n)+\varepsilon_n\log_2(3/2)]/n}
{1-\varepsilon_n}.
\end{equation}
Every heralded $n$-copy protocol satisfying the fidelity constraint in~\eqref{eq:probabilistic-definition}, with success probability $p_n$ and error $\varepsilon_n<1$, satisfies
\begin{equation}\label{eq:block-probabilistic}
\frac{p_n}{n}\log_2M_n\leq \frac{\Esq(\rho)+\log_2(5/2)/n}{1-\varepsilon_n}
.
\end{equation}
\end{theorem}
\begin{proof}
Apply Theorem~\ref{thm:one-shot} and Corollary~\ref{cor:probabilistic} to $\rho^{\otimes n}$, use~\eqref{eq:additivity}, and divide by $n$. This gives~\eqref{eq:block-deterministic} and~\eqref{eq:block-probabilistic} for each $n$, without an asymptotic approximation.

If $\varepsilon_n\to0$, the upper bounds on the left sides of~\eqref{eq:block-deterministic} and~\eqref{eq:block-probabilistic} converge to $\Esq(\rho)$. Thus the limsup of every achievable yield per input copy is at most $\Esq(\rho)$, including when $p_n$ does not converge to one. Taking the supremum over achievable rates gives $\EPD(\rho)\leq\Esq(\rho)$. Every deterministic protocol is a heralded protocol with $p_n=1$, so $\ED(\rho)\leq\EPD(\rho)$. These are the two inequalities in~\eqref{eq:asymptotic-main}.
\end{proof}

These are weak-converse statements: they constrain rates when the error vanishes. At fixed positive error,~\eqref{eq:block-deterministic} retains the factor $1/(1-\varepsilon)$ and does not establish a strong converse. The auxiliary limit in Theorem~\ref{thm:binary} is logically separate from this operational limit; no asymptotic distillation bound was used to prove the one-shot theorem.
\section{Exact evaluations of squashed entanglement}\label{sec:evaluations}
We apply the filtering bounds to states whose supports admit explicit operators with small partial-transpose norms. In the antisymmetric example, the resulting lower bound matches a known quantum extension. In the second family, a classical extension attains the upper bound; the uniform mixtures also illustrate why allowing negative eigenvalues of the filter amplitude can strengthen the lower bound. We finish with a channel consequence of the antisymmetric evaluation.

\subsection{The antisymmetric state}\label{sec:antisymmetric}
We now apply Theorem~\ref{thm:accepting} to a family of states constructed from vectors that change sign when the two parties are interchanged. This family includes the two-qubit singlet and is mixed in larger local dimensions. After introducing the states explicitly, we derive the support bound~\eqref{eq:antisymmetric-support} and compare it with the extension of Christandl, Schuch, and Winter~\cite{ChristandlSchuchWinter2010,ChristandlSchuchWinter2012}. The two bounds coincide in even dimensions.

Fix an orthonormal basis $\{\ket i\}_{i=1}^d$ of each of $A$ and $B$, where $d\geq2$. The swap operator interchanges the tensor factors:
\begin{equation}\label{eq:swap-definition}
F_d\ket i_A\ket j_B=\ket j_A\ket i_B,
\qquad
F_d=\sum_{i,j=1}^d\ket i\bra j\otimes\ket j\bra i.
\end{equation}
Since $F_d=F_d^\dagger$ and $F_d^2=I$, its eigenvalues are $+1$ and $-1$. Their eigenspaces are called the symmetric and antisymmetric subspaces, respectively. An orthonormal basis of the antisymmetric subspace is
\begin{equation}\label{eq:antisymmetric-pair-basis}
\ket{\psi^-_{ij}}\coloneqq
\frac{\ket i_A\ket j_B-\ket j_A\ket i_B}{\sqrt2},
\qquad 1\leq i<j\leq d.
\end{equation}
Indeed, the condition $F_d\ket\psi=-\ket\psi$ forces the coefficient of $\ket i\ket j$ to be the negative of that of $\ket j\ket i$, and forces every coefficient of $\ket i\ket i$ to vanish. Thus the vectors in~\eqref{eq:antisymmetric-pair-basis} span this eigenspace, whose dimension is $\binom d2$.

The corresponding projectors and the antisymmetric state are defined as
\begin{equation}\label{eq:antisymmetric-definitions}
P_\pm\coloneqq\frac{I\pm F_d}{2},
\qquad
\alpha_d\coloneqq\frac{P_-}{\binom d2}
=\frac1{\binom d2}\sum_{1\leq i<j\leq d}\proj{\psi^-_{ij}}.
\end{equation}
Thus $\alpha_d$ is the uniform mixture of the orthogonal states in~\eqref{eq:antisymmetric-pair-basis}. When $d=2$, there is only one such state, the singlet. When $d>2$, the mixture has rank $\binom d2>1$.

\begin{theorem}[The antisymmetric state]\label{thm:antisymmetric}
Let $\alpha_d$ be the state in~\eqref{eq:antisymmetric-definitions}. In every even local dimension $d\geq2$,
\begin{equation}\label{eq:antisymmetric-exact}
\Esq(\alpha_d)=\EPD(\alpha_d)=\ED(\alpha_d)=\log_2\frac{d+2}{d}.
\end{equation}
For every integer $d\geq2$, every state $\rho_{AB}$ on $\mathbb C^d\otimes\mathbb C^d$ satisfying $P_-\rho_{AB}P_-=\rho_{AB}$ obeys
\begin{equation}\label{eq:antisymmetric-support}
\log_2\frac{d+2}{d}\leq\Esq(A;B)_\rho.
\end{equation}
In odd local dimension $d\geq3$,
\begin{equation}\label{eq:antisymmetric-odd}
\log_2\frac{d+2}{d}
\leq\Esq(\alpha_d)\leq\frac12\log_2\frac{d+3}{d-1}.
\end{equation}
The value of $\ED(\alpha_d)$ in~\eqref{eq:antisymmetric-exact} was established by Rains and holds for all $d\geq2$~\cite[Corollary~5.6, Eq.~(5.40)]{Rains2001}. The upper bound in~\eqref{eq:antisymmetric-odd} is due to Christandl, Schuch, and Winter~\cite[Lemma~6]{ChristandlSchuchWinter2012}.
\end{theorem}
\begin{proof}
To establish~\eqref{eq:antisymmetric-support}, we use the effect appearing in Rains's antisymmetric-state construction~\cite[Corollary~5.6, Eq.~(5.43)]{Rains2001}:
\begin{equation}\label{eq:antisymmetric-test}
Q_d\coloneqq P_-+\frac{d-2}{d+2}P_+
=\frac{dI-2F_d}{d+2}.
\end{equation}
Its eigenvalues are $1$ on the antisymmetric subspace and $(d-2)/(d+2)$ on the symmetric subspace. Therefore $0\leq Q_d\leq I$, and $\Tr[Q_d\rho]=1$ whenever $P_-\rho P_-=\rho$. For $d>2$, the added weight on the symmetric subspace reduces the partial-transpose norm without changing this acceptance probability. The coefficient in~\eqref{eq:antisymmetric-test} makes the two partial-transpose eigenvalues have equal magnitude and opposite signs.

Applying $T_B$ to the second expression in~\eqref{eq:swap-definition} gives
\begin{equation}\label{eq:swap-transpose}
T_B(F_d)=\sum_{i,j=1}^d\ket i\ket i\bra j\bra j=d\Phi^d.
\end{equation}
Consequently,
\begin{equation}\label{eq:antisymmetric-transpose}
T_B(Q_d)=\frac{d}{d+2}(I-2\Phi^d),
\qquad
\norm{T_B(Q_d)}=\frac{d}{d+2}.
\end{equation}
For the norm equality, $I-2\Phi^d$ has eigenvalue $-1$ on $\ket{\Phi^d}$ and eigenvalue $+1$ on its orthogonal complement. Applying Theorem~\ref{thm:accepting} now gives~\eqref{eq:antisymmetric-support}. This application supplies the new lower bound on every quantum extension; the effect~\eqref{eq:antisymmetric-test} itself is from Rains's construction.

We next obtain~\eqref{eq:antisymmetric-upper-even} and the upper bound in~\eqref{eq:antisymmetric-odd} by reproducing the extension and entropy calculation of Christandl, Schuch, and Winter~\cite[Lemma~6]{ChristandlSchuchWinter2012}. Their construction generalizes~\eqref{eq:antisymmetric-pair-basis} to $k$ tensor factors, with $2\leq k\leq d$. For a $k$-element subset $S=\{i_1<\cdots<i_k\}$ of $\{1,\ldots,d\}$, define
\begin{equation}\label{eq:antisymmetric-vector}
\ket S_-\coloneqq\frac1{\sqrt{k!}}\sum_{\pi\in\mathfrak S_k}
\operatorname{sgn}(\pi)\ket{i_{\pi(1)}}\cdots\ket{i_{\pi(k)}}.
\end{equation}
Here $\mathfrak S_k$ is the set of permutations of $k$ objects, and $\operatorname{sgn}(\pi)$ is $+1$ for an even permutation and $-1$ for an odd permutation. Interchanging two tensor factors changes the sign of~\eqref{eq:antisymmetric-vector}. Its $k!$ terms are distinct orthogonal basis vectors, which explains the normalization. Different subsets $S$ also give orthogonal vectors, because they contain different basis labels.

These vectors span the totally antisymmetric subspace: antisymmetry forces coefficients with repeated labels to vanish and fixes the relative signs of all coefficients with the same set of labels. The vectors in~\eqref{eq:antisymmetric-vector} therefore form an orthonormal basis of that subspace. Its projector and uniform state are
\begin{equation}\label{eq:antisymmetric-extension}
P_k\coloneqq\sum_{\substack{S\subseteq\{1,\ldots,d\}\\|S|=k}}
\ket S_-\!\bra S_-,
\qquad
\Omega^{(k)}\coloneqq\frac{P_k}{\binom dk}.
\end{equation}
Take the first two factors to be $A,B$, and collect the remaining $k-2$ factors in $E$. To verify that $\Omega^{(k)}$ extends $\alpha_d$ and to compute its four relevant entropies, we calculate the state of any retained $r$ factors. For one retained factor the same construction gives $P_1=I$. For $r=0$, we use $P_0=1$, the scalar state of entropy zero, and the convention $\ket\varnothing_-=1$.

For $0\leq r\leq k$, group the permutations in~\eqref{eq:antisymmetric-vector} according to the subset $R$ of labels occupying the first $r$ factors. This gives
\begin{equation}\label{eq:antisymmetric-schmidt}
\ket S_-=
\frac1{\sqrt{\binom kr}}
\sum_{\substack{R\subseteq S\\|R|=r}}
\eta(R,S)\ket R_-\otimes\ket{S\setminus R}_-,
\end{equation}
where $\eta(R,S)\in\{-1,1\}$ is the sign needed to reorder the concatenated ordered lists $R,S\setminus R$ into the order of $S$. There are $r!(k-r)!$ terms with each choice of $R$, so their normalization coefficient is $\sqrt{r!(k-r)!/k!}=1/\sqrt{\binom kr}$. Distinct complements $S\setminus R$ give orthogonal vectors. Taking the partial trace in~\eqref{eq:antisymmetric-schmidt} therefore gives
\begin{equation}\label{eq:antisymmetric-vector-marginal}
\Tr_{r+1,\ldots,k}[\ket S_-\!\bra S_-]
=\frac1{\binom kr}\sum_{\substack{R\subseteq S\\|R|=r}}\ket R_-\!\bra R_-.
\end{equation}

The state $\Omega^{(k)}$ assigns weight $1/\binom dk$ to each original subset $S$. A fixed $r$-element subset $R$ occurs in $\binom{d-r}{k-r}$ of them, since the other $k-r$ labels may be chosen from its $d-r$-element complement. Its weight in the marginal of $\Omega^{(k)}$ is consequently
\begin{equation}\label{eq:antisymmetric-counting}
\frac{\binom{d-r}{k-r}}{\binom dk\binom kr}
=\frac1{\binom dr}.
\end{equation}
Permuting the tensor factors changes each antisymmetric vector only by a sign, so its projector is unchanged. The same marginal formula holds for every choice of $r$ retained factors. Thus each such marginal is $P_r/\binom dr$. It has $\binom dr$ nonzero eigenvalues, all equal to $1/\binom dr$, and hence has entropy $\log_2\binom dr$. In particular, the $AB$ marginal is $\alpha_d$, so $\Omega^{(k)}$ is a valid extension. Figure~\ref{fig:antisymmetric} illustrates these marginal entropies.

The systems $AE$ and $BE$ each contain $k-1$ factors, $E$ contains $k-2$, and $ABE$ contains $k$. Substitution into the definition of conditional mutual information gives
\begin{align}
I(A;B|E)_{\Omega^{(k)}}
&=2\log_2\binom d{k-1}-\log_2\binom d{k-2}-\log_2\binom dk
\label{eq:antisymmetric-cmi-one}\\
&=\log_2\left(\frac{\binom d{k-1}}{\binom d{k-2}}
\frac{\binom d{k-1}}{\binom dk}\right)\label{eq:antisymmetric-cmi-ratios}\\
&=\log_2\frac{k(d-k+2)}{(k-1)(d-k+1)}.
\label{eq:antisymmetric-cmi-two}
\end{align}
Equation~\eqref{eq:antisymmetric-cmi-two} follows from the binomial ratios
$\binom d{k-1}/\binom d{k-2}=(d-k+2)/(k-1)$ and
$\binom d{k-1}/\binom dk=k/(d-k+1)$.
If $d$ is even, choose $k=d/2+1$. Both ratios then equal $(d+2)/d$, so
\begin{equation}\label{eq:antisymmetric-upper-even}
\frac12 I(A;B|E)_{\Omega^{(d/2+1)}}=\log_2\frac{d+2}{d}.
\end{equation}
The definition~\eqref{eq:squashed} gives $\Esq(\alpha_d)\leq\frac12 I(A;B|E)_{\Omega^{(d/2+1)}}$. Combining this upper bound with~\eqref{eq:antisymmetric-support} gives the squashed-entanglement equality in~\eqref{eq:antisymmetric-exact}. For odd $d$, choose $k=(d+1)/2$ in~\eqref{eq:antisymmetric-cmi-two}; the product in its logarithm is $(d+3)/(d-1)$, which gives the upper bound in~\eqref{eq:antisymmetric-odd}. These extension upper bounds are those of Christandl, Schuch, and Winter~\cite[Lemma~6]{ChristandlSchuchWinter2012}.

Finally, Rains established $\ED(\alpha_d)=\log_2((d+2)/d)$ for every $d\geq2$~\cite[Corollary~5.6, Eq.~(5.40)]{Rains2001}. In even dimensions,~\eqref{eq:asymptotic-main} places $\EPD(\alpha_d)$ between this value and $\Esq(\alpha_d)$. This gives the remaining equalities in~\eqref{eq:antisymmetric-exact}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=west] at (0,3.25) {Marginal};
\node at (3.0,3.25) {$A$};
\node at (4.1,3.25) {$B$};
\node at (5.2,3.25) {$E_1$};
\node at (6.3,3.25) {$E_2$};
\node[anchor=west] at (7.3,3.25) {Entropy};
\draw[thin] (0,2.9)--(10.3,2.9);
\foreach \y/\label/\entropy in {2.4/ABE/{\log_2\binom64=\log_2 15},1.65/AE/{\log_2\binom63=\log_2 20},0.9/BE/{\log_2\binom63=\log_2 20},0.15/E/{\log_2\binom62=\log_2 15}}{
  \node[anchor=west] at (0,\y) {$\label$};
  \node[anchor=west] at (7.3,\y) {$\entropy$};
}
\foreach \x/\y in {3/2.4,4.1/2.4,5.2/2.4,6.3/2.4,3/1.65,5.2/1.65,6.3/1.65,4.1/0.9,5.2/0.9,6.3/0.9,5.2/0.15,6.3/0.15}{
 \filldraw[draw=retain,fill=retain] (\x,\y) circle (0.12);
}
\foreach \x/\y in {4.1/1.65,3/0.9,3/0.15,4.1/0.15}{
 \draw[draw=gray] (\x,\y) circle (0.12);
}
\draw[thin] (0,-0.3)--(10.3,-0.3);
\node[anchor=west,text=retain] at (0,-0.8)
 {$I(A;B|E)=H(AE)+H(BE)-H(E)-H(ABE)=2\log_2(4/3)$};
\end{tikzpicture}
\caption{The Christandl--Schuch--Winter extension for $d=6$ and $k=4$. A filled circle denotes a retained tensor factor, and an open circle denotes a factor that is traced out. Each retained $r$-factor state is the uniform state on the totally antisymmetric subspace of those factors and has entropy $\log_2\binom6r$. The four marginal entropies give $I(A;B|E)=2\log_2 20-2\log_2 15=2\log_2(4/3)$. Here $E=E_1E_2$ is a mathematical extension, without an assumed physical owner. Equations~\eqref{eq:antisymmetric-support} and~\eqref{eq:antisymmetric-upper-even} show that this extension attains the squashing infimum.}
\label{fig:antisymmetric}
\end{figure}

Christandl, Schuch, and Winter explicitly conjectured the even-dimensional equality in~\cite{ChristandlSchuchWinter2010} and after Lemma~6 of~\cite{ChristandlSchuchWinter2012}. The proof of Theorem~\ref{thm:antisymmetric} establishes that their extension is optimal among all quantum extensions, including those outside the family~\eqref{eq:antisymmetric-extension}. For $d=2$, the formula gives one ebit, as it must for the singlet. For $d=4$ and $d=6$, it gives $\log_2(3/2)$ and $\log_2(4/3)$, respectively. The support bound~\eqref{eq:antisymmetric-support} need not be tight for another state on the same subspace; a pure antisymmetric state can have larger entanglement.

\subsection{Mixtures of pair states}\label{sec:pair-mixtures}
The antisymmetric example uses a positive filter amplitude. We next exploit the additional freedom in Theorem~\ref{thm:accepting} to obtain a different family of exact values. The states are mixtures of vectors with one ebit of entanglement. The lower bound shows that discarding the classical label of the mixture does not reduce their squashed entanglement.

On $\mathbb C^d\otimes\mathbb C^d$, define
\begin{equation}\label{eq:pair-definitions}
\Pi_d\coloneqq\sum_{i=1}^d\proj{ii},
\qquad
\ket{\varphi_{ij}}\coloneqq\frac{\ket{ii}-\ket{jj}}{\sqrt2},
\quad 1\leq i<j\leq d.
\end{equation}
The projector $\Pi_d$ has range spanned by the vectors $\ket{ii}$. A state supported on this range has the form $\sum_{i,j}c_{ij}\ket{ii}\bra{jj}$, with $C=(c_{ij})\geq0$ and $\Tr C=1$, and is called a maximally correlated state. This subspace differs from the antisymmetric subspace: the vectors $\ket{\varphi_{ij}}$ are unchanged when $A$ and $B$ are exchanged. Each is orthogonal to $\ket{\Phi^d}$, so they lie in the range of the projector $\Pi_d-\Phi^d$. They need not be mutually orthogonal.

\begin{proposition}[Exact values for pair-state mixtures]\label{prop:pair-mixtures}
Let $d\in\{3,4\}$, let $A$ and $B$ have dimension $d$, and let $(p_{ij})_{1\leq i<j\leq d}$ be a probability distribution. For the vectors in~\eqref{eq:pair-definitions}, define
\begin{equation}\label{eq:pair-mixture}
\rho_{AB}\coloneqq\sum_{i<j}p_{ij}\proj{\varphi_{ij}}.
\end{equation}
Then
\begin{equation}\label{eq:pair-exact}
\Et(\rho_{AB})=\Esq(A;B)_\rho=1.
\end{equation}
Every state $\sigma_{AB}$ supported on the range of $\Pi_d-\Phi^d$ satisfies $1\leq\Esq(A;B)_\sigma$, whether or not it has the form~\eqref{eq:pair-mixture}.
\end{proposition}
\begin{proof}
For the lower bound, one feasible operator in~\eqref{eq:tempered-definition} works throughout the supporting subspace. For the upper bound, we retain the preparation label as a classical conditioning system.

Consider
\begin{equation}\label{eq:pair-witness}
X_d\coloneqq2\Pi_d-d\Phi^d.
\end{equation}
For $d=3$, this is the witness of Lami and Regula~\cite[Eq.~(20), Eqs.~(S64)--(S69)]{LamiRegula2023}. It also belongs to the family of witnesses for maximally correlated projector states in~\cite[Proposition~7, Eqs.~(S24) and~(S26)]{SenLami2026}. We use it here to bound squashed entanglement through Corollary~\ref{cor:tempered}.

The operator $X_d$ has eigenvalue $2$ on the range of $\Pi_d-\Phi^d$, eigenvalue $2-d$ on $\ket{\Phi^d}$, and eigenvalue zero on the orthogonal complement of the range of $\Pi_d$. Thus $\norm{X_d}=2$ for $d=3,4$, and $\Tr[X_d\sigma]=2$ for every state $\sigma$ in the stated subspace. By~\eqref{eq:swap-transpose}, $T_B(\Phi^d)=F_d/d$, while $T_B(\Pi_d)=\Pi_d$. Therefore
\begin{align}
T_B(X_d)&=2\Pi_d-F_d,\label{eq:pair-transpose}\\
[T_B(X_d)]^2
&=4\Pi_d-2\Pi_dF_d-2F_d\Pi_d+I=I.\label{eq:pair-square}
\end{align}
The last equality uses $\Pi_d^2=\Pi_d$, $F_d^2=I$, and $F_d\Pi_d=\Pi_dF_d=\Pi_d$. Since $T_B(X_d)$ is Hermitian,~\eqref{eq:pair-square} gives $\norm{T_B(X_d)}=1$. The operator~\eqref{eq:pair-witness} is consequently feasible in~\eqref{eq:tempered-definition}, and
\begin{equation}\label{eq:pair-lower}
1\leq\Et(\sigma)\leq\Esq(\sigma).
\end{equation}
This proves the support assertion and the required lower bound for $\rho$.

For the upper bound, let $K$ have orthonormal vectors $\ket{ij}_K$, indexed by $i<j$, and define the extension
\begin{equation}\label{eq:pair-extension}
\theta_{ABK}\coloneqq
\sum_{i<j}p_{ij}\proj{\varphi_{ij}}_{AB}\otimes\proj{ij}_K.
\end{equation}
Tracing out $K$ gives~\eqref{eq:pair-mixture}. Each conditional state is pure, and its $A$ and $B$ marginals have two nonzero eigenvalues, both equal to $1/2$. Hence its mutual information is $1+1-0=2$. The entropy formula for a state with orthogonal classical labels makes conditional mutual information the corresponding average, so
\begin{equation}\label{eq:pair-upper}
\frac12 I(A;B|K)_\theta
=\frac12\sum_{i<j}p_{ij}I(A;B)_{\varphi_{ij}}
=\sum_{i<j}p_{ij}=1.
\end{equation}
Zero-weight terms are omitted. The definition~\eqref{eq:squashed} gives $\Esq(\rho)\leq1$. Combining this with~\eqref{eq:pair-lower} proves~\eqref{eq:pair-exact}.
\end{proof}

The equality $\Et(\rho)=1$ also follows from the known cost bound~\cite[Remark~S8]{LamiRegula2023}, the witness~\eqref{eq:pair-witness}, and preparation of~\eqref{eq:pair-mixture} from one ebit. The new conclusion in~\eqref{eq:pair-exact} is $\Esq(\rho)=1$.

The uniform mixture has a useful closed form:
\begin{equation}\label{eq:omega-definition}
\omega_d\coloneqq\frac1{\binom d2}\sum_{i<j}\proj{\varphi_{ij}}
=\frac{\Pi_d-\Phi^d}{d-1}.
\end{equation}
To verify the equality, each diagonal term $\proj{ii}$ occurs $d-1$ times in the sum, with coefficient $1/2$, and each off-diagonal term $\ket{ii}\bra{jj}$ occurs once with coefficient $-1/2$. Thus the sum is $\frac d2(\Pi_d-\Phi^d)$. The qutrit state $\omega_3$ is the irreversibility example of~\cite[Eq.~(19)]{LamiRegula2023}.

These uniform states show that the negative eigenvalue of $X_d$ has a substantive role. If an effect $0\leq Q\leq I$ satisfies $\Tr[Q\omega_d]=1$, it is the identity on the support of $\omega_d$ and therefore $Q\geq\Pi_d-\Phi^d$. It follows that
\begin{equation}\label{eq:positive-filter-limit}
\frac{d-1}{d}
\leq\bra{ii}Q\ket{ii}
=\bra{ii}T_B(Q)\ket{ii}
\leq\norm{T_B(Q)}.
\end{equation}
The effect $Q=\Pi_d-\Phi^d$ attains this norm: its partial transpose is $\Pi_d-F_d/d$, whose eigenvalues are $1-1/d$ on the range of $\Pi_d$ and $\pm1/d$ on its orthogonal complement. Thus the best positive-effect lower bound from Theorem~\ref{thm:accepting} is $\log_2(d/(d-1))$. Hermitian contractions improve it to one for $d=3,4$.

For comparison, Rains's formula for maximally correlated states~\cite[Theorem~6.2, Eqs.~(6.12)--(6.13)]{Rains2001} gives
\begin{equation}\label{eq:omega-distillation}
\ED(\omega_d)=\log_2\frac d{d-1}<1=\Esq(\omega_d),
\qquad d=3,4.
\end{equation}
Here is the short calculation, following the argument for $d=3$ in~\cite[Eq.~(S63)]{LamiRegula2023}. The marginals of~\eqref{eq:omega-definition} are $I/d$, and the joint state is uniform on a subspace of dimension $d-1$. Its coherent information is consequently $H(B)-H(AB)=\log_2d-\log_2(d-1)$, which is achievable by the one-way LOCC hashing theorem of Devetak and Winter~\cite[Theorem~3.1]{DevetakWinter2005}. For the converse, Rains's bound states that $\ED(\xi)\leq D(\xi\|\zeta)$ for every PPT state $\zeta$~\cite[Theorem~4.11, Eq.~(4.43)]{Rains2001}. Taking the separable state $\zeta=\Pi_d/d$ gives $D(\omega_d\|\Pi_d/d)=\log_2d-H(AB)_{\omega_d}=\log_2(d/(d-1))$, which proves the matching upper bound. The distillation calculation and the qutrit cost result are prior work. Equation~\eqref{eq:pair-exact} supplies the squashed-entanglement evaluation, which is not implied by the cost result alone.

\subsection{The Werner--Holevo channel}\label{sec:werner-holevo}
The antisymmetric-state result also evaluates an entanglement measure of a noisy channel. The reason is that the Werner--Holevo channel can both produce the antisymmetric state and be simulated using it. We recall the two directions of this relation so that the channel conclusion requires no additional optimization argument.

For a channel $\mathcal N\colon A\to B$, its squashed entanglement is defined as~\cite[Definition~1, Eq.~(4)]{TakeokaGuhaWilde2014}
\begin{equation}\label{eq:channel-squashed}
\Esq(\mathcal N)\coloneqq
\sup\left\{\Esq(R;B)_{(\id_R\otimes\mathcal N)(\psi_{RA})}:
\psi_{RA}\text{ pure},\ d_R=d_A\right\}.
\end{equation}
The reference $R$ is retained by the sender. The Werner--Holevo channel $\mathcal W_d\colon A\to B$, with $d_A=d_B=d\geq2$, is defined by
\begin{equation}\label{eq:werner-holevo-channel}
\mathcal W_d(X)\coloneqq\frac{(\Tr X)I-X^{\mathsf T}}{d-1}.
\end{equation}
Its normalized Choi state is
\begin{equation}\label{eq:werner-holevo-choi}
(\id_R\otimes\mathcal W_d)(\Phi^d_{RA})
=\frac{I_{RB}-F_d}{d(d-1)}=\alpha_d.
\end{equation}
This state is positive semidefinite and has marginal $I_R/d$, so~\eqref{eq:werner-holevo-channel} is completely positive and trace preserving by the Choi criterion.

\begin{corollary}[Channel squashed entanglement]\label{cor:werner-holevo}
For every $d\geq2$, the channel in~\eqref{eq:werner-holevo-channel} satisfies $\Esq(\mathcal W_d)=\Esq(\alpha_d)$. In particular,
\begin{equation}\label{eq:werner-holevo-exact}
\Esq(\mathcal W_d)=\log_2\frac{d+2}{d},
\qquad d\geq2\text{ even}.
\end{equation}
The state--channel equality is an instance of the transfer theorem for channels implementable from their image~\cite[Theorem~A.1]{ChristandlMuellerHermes2017}, using the simulation recalled below. The numerical evaluation~\eqref{eq:werner-holevo-exact} follows from Theorem~\ref{thm:antisymmetric}.
\end{corollary}
\begin{proof}
Equation~\eqref{eq:werner-holevo-choi} gives $\Esq(\alpha_d)\leq\Esq(\mathcal W_d)$ by selecting a maximally entangled input. For the reverse inequality, the channel obeys the covariance relation
\begin{equation}\label{eq:werner-holevo-covariance}
\mathcal W_d(UXU^\dagger)
=\overline U\,\mathcal W_d(X)\,\overline U^\dagger
\end{equation}
for every unitary $U$, where the bar denotes entrywise complex conjugation. This follows by transposing $UXU^\dagger$ in~\eqref{eq:werner-holevo-channel}. To see how the covariance gives a simulation, use the resource $\alpha_{A_0B}=(\id_{A_0}\otimes\mathcal W_d)(\Phi^d)$, with $A_0$ held by the sender and $B$ by the receiver. Let $U_x$ be the uncorrected teleportation unitary associated with Bell outcome $x$ on $AA_0$. For an input state $X_A$, the receiver's conditional state is
\begin{equation}\label{eq:teleportation-output}
\mathcal W_d(U_xXU_x^\dagger)
=\overline U_x\mathcal W_d(X)\overline U_x^\dagger,
\end{equation}
by~\eqref{eq:werner-holevo-covariance}. After the sender communicates $x$, the receiver applies $\overline U_x^\dagger$ and obtains $\mathcal W_d(X)$. The same identity holds with the reference $R$ untouched. This is an LOCC simulation using one copy of the Choi state~\cite[Section~II, Eqs.~(5)--(8), and Appendix~A]{CopeGoodenoughPirandola2018}.

For an arbitrary input $\psi_{RA}$ in~\eqref{eq:channel-squashed}, the sender initially holds both $R$ and $A$. Appending this local state to the shared resource $\alpha_d$ leaves its squashed entanglement unchanged. LOCC monotonicity~\cite[Proposition~3]{ChristandlWinter2004} bounds the simulated output's squashed entanglement by $\Esq(\alpha_d)$. Taking the supremum over $\psi_{RA}$ proves the reverse inequality. Apply~\eqref{eq:antisymmetric-exact} to obtain~\eqref{eq:werner-holevo-exact}.
\end{proof}

The value in~\eqref{eq:werner-holevo-exact} also coincides with the PPT-preserving coding capacity already obtained by Leung and Matthews~\cite[Eq.~(63)]{LeungMatthews2015}. The new conclusion here is the explicit squashed-entanglement value. This channel argument uses LOCC simulation of this particular family; it does not require monotonicity of squashed entanglement under PPT operations.

\section{Conclusion}\label{sec:conclusion}
\subsection{Summary}
We have proved a squashed-entanglement upper bound on one-shot PPT distillation, with a fidelity correction independent of the input dimensions. Additivity gives the deterministic and expected-yield asymptotic converses. For the antisymmetric state in even dimension, the bound matches the known PPT distillation rate and the Christandl--Schuch--Winter extension, resolving their conjecture.

A completely positive comparison, valid with arbitrary quantum side information, is the common ingredient. The Choi identity~\eqref{eq:choi-identity} relates its constant to a partial-transpose norm. Relative-entropy data processing controls exact and nearly certain acceptance; binary typicality yields the finite-probability and distillation bounds. The proof assumes neither PPT monotonicity nor an asymptotic distillation converse.

Allowing Hermitian contractions in the exact argument gives $\Et\leq\Esq$. This bound certifies one ebit for every mixture in~\eqref{eq:pair-mixture} in dimensions three and four, attained by a classical extension. The uniform mixtures have smaller PPT distillation rates. The antisymmetric evaluation also determines the squashed entanglement of the Werner--Holevo channel in even dimensions.

\subsection{Future directions}
The exact squashed entanglement of $\alpha_d$ in odd dimension remains undetermined by the present bounds. It would be useful to decide whether the lower bound in~\eqref{eq:antisymmetric-odd} is attainable by an extension outside the antisymmetric family. A second question is whether the finite-error correction in~\eqref{eq:main-finite-error}, or the uniform heralded bound~\eqref{eq:probabilistic-upper}, can be improved. The present argument does not establish a strong converse for squashed entanglement.

More generally, the completely positive comparison in Lemma~\ref{lem:cp-comparison} suggests looking for other filter amplitudes with small partial-transpose norm and suitable action on the input state. The support constraint in tempered negativity makes its unsmoothed bound vanish on full-rank states. Developing useful approximate versions of the Hermitian-contraction bound could therefore extend the computable estimates to noisy perturbations of the exact examples. Such an extension would need to control the disturbance caused by the amplitude, not only the probability of its filter outcome.

\section*{Acknowledgments}
The author acknowledges support from the School of Electrical and Computer Engineering at Cornell University.

\section*{Statement on the use of artificial intelligence}
OpenAI's ChatGPT was used to assist with proof formulation and development, mathematical exploration, literature searches, manuscript drafting and revision, and LaTeX preparation. Separately prompted AI instances were also used for internal checks of mathematical arguments and exposition. These checks do not constitute independent human peer review or formal verification. Responsibility for the manuscript rests with the author.

\FloatBarrier
\bibliographystyle{unsrtnat}
{\small
\renewcommand{\bibsection}{\section*{\refname}}
\setlength{\bibsep}{3pt plus 1pt minus 1pt}
\interlinepenalty=10000
\bibliography{references}}
\end{document}